\documentclass[11pt,reqno]{amsart}
\usepackage[letterpaper,textwidth=5.80in,textheight=8.70in,centering]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,mathtools,microtype,booktabs,tikz}
\usetikzlibrary{arrows.meta}
\definecolor{ink}{HTML}{14496B}
\definecolor{accent}{HTML}{A64B25}
\ifdefined\pdfglyphtounicode
  \pdfglyphtounicode{mu}{03BC}
  \pdfglyphtounicode{integraltext}{222B}
  \pdfglyphtounicode{integraldisplay}{222B}
  \pdfglyphtounicode{summationtext}{2211}
  \pdfglyphtounicode{summationdisplay}{2211}
  \pdfglyphtounicode{producttext}{220F}
  \pdfglyphtounicode{productdisplay}{220F}
\fi
\ifdefined\pdfinterwordspaceon\pdfinterwordspaceon\fi
\usepackage[unicode,hidelinks,bookmarksnumbered]{hyperref}
\hypersetup{pdftitle={Parabolic Hausdorff dimension of caloric measure},
 pdfauthor={Yibo Peng, Haotian Tang, Zhihao Zheng},
 pdfsubject={Uniform dimension bounds and first exits from time-dependent domains},
 pdfkeywords={caloric measure, Hausdorff dimension, first passage, packing dimension}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}{Lemma}
\newtheorem{proposition}{Proposition}
\newtheorem*{corollary}{Corollary}
\theoremstyle{remark}
\newtheorem*{remark}{Remark}
\makeatletter
\renewcommand{\subsection}{\@startsection{subsection}{2}{\z@}%
  {-1.05\baselineskip plus -.2\baselineskip minus -.1\baselineskip}%
  {.45\baselineskip}{\normalfont\itshape\raggedright}}
\makeatother
\newcommand{\R}{\mathbb R}
\newcommand{\Z}{\mathbb Z}
\newcommand{\E}{\mathbb E}
\newcommand{\bone}{\mathbf 1}
\newcommand{\dd}{\,\mathrm d}
\DeclareMathOperator{\dist}{dist}
\DeclareMathOperator{\supp}{supp}
\newcommand{\HH}{\mathcal H}
\newcommand{\dH}{\dim_{\mathrm{H},p}}
\newcommand{\dP}{\dim_{\mathrm{P},p}}
\newcommand{\udim}{\mathop{\overline{\mathrm{dim}}}\nolimits_{\mathrm{H},p}}
\newcommand{\ldim}{\mathop{\underline{\mathrm{dim}}}\nolimits_{\mathrm{H},p}}
\newcommand{\dcal}{d_{\mathrm{cal},n}}
\newcommand{\eps}{\varepsilon}
\newcommand{\norm}[1]{\lVert #1\rVert}

\newcommand{\Id}{\mathrm{Id}}
\allowdisplaybreaks[1]
\title[Parabolic Hausdorff dimension of caloric measure]{Parabolic Hausdorff dimension\\of caloric measure}
\author[Yibo Peng]{Yibo Peng\textsuperscript{1}}
\author[Haotian Tang]{Haotian Tang\textsuperscript{1}}
\author[Zhihao Zheng]{Zhihao Zheng\textsuperscript{2}}
\newcommand{\mathaffiliation}{School of Mathematical Sciences, Beijing Normal University, Beijing, China}
\newcommand{\physicsaffiliation}{School of Physics and Astronomy, Beijing Normal University, Beijing, China}
\makeatletter
\renewcommand{\@setauthors}{%
  \begingroup
  \centering
  \author@andify\authors
  \vspace{12pt}%
  {\normalsize\scshape\authors\par}%
  \vspace{5pt}%
  {\footnotesize
    \textsuperscript{1}\mathaffiliation\par
    \textsuperscript{2}\physicsaffiliation\par}%
  \endgroup
}
\makeatother
\date{December 15, 2026}
\subjclass[2020]{Primary 31B15, 35K05. Secondary 28A78, 60J65.}
\keywords{Caloric measure, parabolic Hausdorff dimension, Brownian first passage}
\begin{document}
\raggedbottom
\begin{abstract}
In \(n\) space dimensions we prove that the supremum of the upper
parabolic Hausdorff dimension of caloric measure lies strictly above
\(n+1+1/4170\) and is at most \(n+4/3\). The upper bound follows
from a comparison between the Fisher information of the surviving
heat density and the entropy of the exit law. For the lower bound we
construct a Cantor set that absorbs a Brownian particle only at
prescribed times. In a bounded connected example every set of positive
caloric measure has dimension greater than \(n+1\) for every pole
and both time directions. This separates the caloric and harmonic
Bourgain constants in space dimensions one and two.
\end{abstract}
\maketitle

\section{Introduction}\label{sec:intro}

Caloric measure records both the place and the time at which a
Brownian path leaves a domain. In a spatial half-space these two
variables contribute \(n-1\) and \(2\) to the parabolic Hausdorff
dimension. We show that a time-dependent boundary can raise the
dimension above their sum even in one space dimension.

Let \(B\) be standard Brownian motion in \(\R^n\). From a pole
\(z=(X,T)\) in an open set \(\Omega\subset\R^{n+1}\), run
\[
 Z_u=(X+\sqrt2 B_u,T-u),\qquad
 \tau=\inf\{u>0:Z_u\notin\Omega\}.
\]
The distribution of \(Z_\tau\) on \(\{\tau<\infty\}\) is the
caloric measure \(\mu=\mu_\Omega^z\) in the first-exit sense.
Replacing \(T-u\) by \(T+u\) gives the adjoint law. Write
\[
 d_p((x,t),(y,s))=\max\{|x-y|,\sqrt{|t-s|}\},\qquad
 \udim\mu=\inf_{\mu(E^c)=0}\dH E ,
\]
where \(\dH\) denotes Hausdorff dimension in \(d_p\) and \(E\)
ranges over Borel sets. Let \(\dcal\) be the supremum of
\(\udim\mu\) over open sets and poles with \(\mu\ne0\).

\begin{theorem}\label{th:main}
For every \(n\ge1\),
\begin{equation}\label{eq:headline}
 n+1+\frac{1}{4170}\;<\;d_{\mathrm{cal},n}\;\le\;n+\frac43 .
\end{equation}
The estimate applies in both time directions. For the strict lower
bound one can take a fixed pole with exit time bounded by seven.
\end{theorem}

Conditioning on finite exit leaves the dimension unchanged. In a
spatial half-space, from normal height \(b>0\) and tangential
position \(X'\), the exit law in elapsed time has density
\[
 b(4\pi)^{-n/2}u^{-(n+2)/2}
       \exp\!\left(-\frac{b^2+|y-X'|^2}{4u}\right),\qquad u>0.
\]
This follows from reflection in the normal coordinate and independence
in the others. The density is strictly positive and boundary volume
scales as \(r^{n+1}\). The dimension is exactly \(n+1\).

The lower bound in \eqref{eq:headline} requires a high-dimensional
part of the exit law at one pole. A different construction gives a
bound for every positive part at every pole of the same domain.
For a finite nonzero measure put
\[
 \ldim\mu=\inf\{\dH E:E\text{ is Borel and }\mu(E)>0\}.
\]

\begin{theorem}\label{th:bounded}
For each \(n\ge1\) there is a bounded connected open set
\(\Omega_n\subset(-1,1)^n\times(-1,1)\), symmetric under time
reflection, with the following properties for both clocks.
Every interior pole has exit time at most two and
\begin{equation}\label{eq:every}
 \ldim\mu_{\Omega_n}^z>n+1+\frac{1}{26000}.
\end{equation}
The irregular points of the essential boundary lie in a set of
parabolic Hausdorff dimension at most \(n-1+1/33\).
\end{theorem}

For harmonic measure in \(\R^n\), Bourgain \cite{Bourgain} proved
a dimension bound strictly below \(n\) for \(n\ge3\).
Badger and Genschaw \cite{BG} proved a corresponding bound
\(n+2-\beta_n\), with \(\beta_n>0\), for caloric measure when the
essential boundary is regular outside a polar set. Denote the optimal
gaps in the elliptic and parabolic problems by \(b_n\) and \(\beta_n\),
respectively. Comparison on cylinders gives \(\beta_n\le b_n\).
Theorem~\ref{th:bounded} answers their question about equality
\cite[Question~6.4]{BG} in the first two dimensions.

\begin{corollary}
For \(n=1,2\), one has \(\beta_n<1-1/26000<b_n=1\).
\end{corollary}
\begin{proof}
Theorem~\ref{th:bounded} applies in the required class by the
polar-set criterion of Taylor and Watson \cite{TW}. We identify the
Brownian and Perron measures in Section~\ref{sec:bounded}.
For \(n=1\) the exit distribution of an interval is supported on
its endpoints. For \(n=2\) the theorem of Jones and Wolff \cite{JW}
gives the upper bound one for the dimension of harmonic measure,
and the disk attains it. Thus \(b_1=b_2=1\).
\end{proof}

The proof of the upper bound begins with a set on which the exit
measure has small mass in every sufficiently small ball. In
Section~\ref{sec:contact} we show that this forces rapid decay of the
surviving heat density near the set. The heat equation then gives
a lower bound on its Fisher information. For the reverse estimate
we adapt the supporting paraboloids of Colbrook and Sadeghi
\cite[\S3]{CS} to space-time. First contact in time supplies the
sign of an additional determinant factor. Subtraction of the source
term before integration over the opening yields the entropy estimate
of Section~\ref{sec:area}.

The construction in Section~\ref{sec:clocks} starts with two nearby
absorbing points on the line. A brief interval of free motion splits
the returning flux between them. Section~\ref{sec:pair} quantifies
this effect by estimating a power of the two time densities.
Iteration introduces a difficulty. A contact accepted at the finest
scale may occur while an older constraint is inactive.
Sections~\ref{sec:kernel} and~\ref{sec:transfer} control the extra
motion until all constraints hold on the same path. We pass to a
fixed domain in Sections~\ref{sec:selection} and~\ref{sec:bounded}.
Finally, Section~\ref{sec:packing} gives an example in which every
positive part of the exit law has full parabolic packing dimension.

\section{The surviving heat density}\label{sec:contact}

Translate the pole to the origin and let \(t\) denote elapsed time.
The change of coordinates preserves \(d_p\). We denote the transformed
exit measure by \(\mu\) and the open parabolic ball of center \(z\)
and radius \(r\) by \(Q(z,r)\). Define
\begin{equation}\label{eq:G}
 W(x,t)=
 \begin{cases}
 (4\pi t)^{-n/2}\exp\!\bigl(-|x|^2/(4t)\bigr), & t>0,\\[2pt]
 0, & t\le0,
 \end{cases}
 \qquad G=W-W*\mu .
\end{equation}
At time \(t>0\), the strong Markov property subtracts precisely the
paths with \(\tau<t\). Thus \(G(\cdot,t)\) is a version of the density on
\(\{\tau\ge t\}\). This convention matters at a deterministic exit
time. Lower semicontinuity of the extended kernel implies upper
semicontinuity of \(G\) on the positive-time half-space. In particular \(0\le G\le W\)
pointwise, since a negative value would force negativity on a spatial
open ball. The fundamental solution identity reads
\begin{equation}\label{eq:heat}
 (\Delta-\partial_t)G=\mu\qquad\text{in }\R^n\times(0,\infty).
\end{equation}

\begin{lemma}\label{lem:F}
Let \(V\) be open in positive time and suppose
\(n+1<s<\udim(\mu|_V)\). Put \(d=n+2-s\). There are a compact
set \(F\subset V\) with \(\mu(F)>0\) and constants \(C,r_0>0\)
such that for \(z\in F\) and \(0<r<r_0\),
\begin{equation}\label{eq:contact}
 \mu(Q(z,r))\le Cr^s,\qquad G(z)=0,\qquad
 \sup_{Q(z,r)}G\le Cr^{2-d}.
\end{equation}
\end{lemma}
\begin{proof}
The set of infinite upper \(s\)-density for the full measure \(\mu\)
has Hausdorff dimension at most \(s\). Indeed, apply the five-ball
covering lemma to arbitrarily small balls with mass exceeding
\(k r^s\). The sum of the \(s\)-powers of the enlarged radii is at
most \(5^s/k\). Let \(k\) tend to infinity.
The complement in \(V\) has positive mass. Taking countably many
possible integer bounds and reciprocal radius cutoffs, then using
inner regularity, yields a compact \(K\) in the exit boundary with
positive mass, the first estimate in \eqref{eq:contact} and
\(0<t_1\le t\le t_2\). For \(\nu=\mu|_K\) the same growth bound
holds at arbitrary centers by doubling the radius.

Consider the future potential \(U(y)=\int W(z-y)\dd\nu(z)\), where
\(y,z\) denote space-time points. The contribution up to distance
\(r\) is \(O(r^{s-n})\) uniformly by dyadic summation. Hence \(U\)
is bounded and continuous. It is backward caloric away from \(K\)
and zero after \(t_2\). Stop \(U\) along the particle on compact
interior exhaustions up to time \(t_2+1\). Continuity and bounded
convergence give \(U(0)=\int U\dd\mu\), with zero contribution from
any surviving path. Tonelli and \eqref{eq:G} give
\(\int G\dd\nu=0\). Take a positive-mass compact \(F\subset K\)
on which \(G\) vanishes.

For \(z\in F\) let \(w=z+(h,b)\in Q(z,r)\). At \(z\), integration
over \(Q(z,4r)\) costs \(O(r^{s-n})\) for \(W\) and
\(O(r^{s-n-1})\) for \(\nabla W\). At \(w\) we may drop this part of
the subtracted potential in an upper bound. On each remaining annulus
of radius \(R\), the spatial Hessian and the time derivative of \(W\)
are \(O(R^{-n-2})\), including across zero lag away from the origin.
Taylor expansion in space and a first difference in time give an error
\[
 O\left(r^2+r^2\sum_{4r\le R\le r_0}R^{s-n-2}\right)
       =O(r^{2-d}),
\]
where the sum is dyadic. We used finite mass beyond \(r_0\) and
smoothness of the pole term. Consequently
\[
 0\le G(w)\le h\cdot b_z+Cr^{2-d},\qquad
 b_z=\nabla W(z)-\int\nabla W(z-y)\dd\mu(y).
\]
Set \(b=0\) and \(h=\pm re_i/2\). Since \(2-d>1\), division by
\(r\) and passage to the limit force \(b_z=0\) in each component.
\end{proof}

We next compare the rates at which two integrals grow as the scale
of regularization tends to zero. Write \(m=\mu(F)>0\).
Given \(\eta>0\), take
\(F\subset U\Subset V\) with \(\mu(\overline U\setminus F)\le\eta\).
Let \(\psi=\phi^2\) for a smooth compactly supported cutoff in \(U\)
with \(0\le\psi\le1\) and \(\psi=1\) near \(F\). For a smooth
nonnegative mollifier of mass one supported in the unit parabolic
ball put
\[
 \Phi_\eps(x,t)=\eps^{-n-2}\Phi(x/\eps,t/\eps^2),\quad
 v=G*\Phi_\eps+\eps^4,\quad f=\mu*\Phi_\eps,\quad
 \ell=\log(1/\eps).
\]
Fix \(t_0>0\) below the time projection of \(\supp\psi\).
For all sufficiently small \(\eps>0\), we have
\((\Delta-\partial_t)v=f\) on \(t\ge t_0\),
and \(v\) is uniformly bounded on the entire half-space \(t\ge t_0\)
by \eqref{eq:G}. Define
\[
 I=\int\psi\frac{|\nabla v|^2}{v},\qquad
 H=\int\psi f\log f,\qquad M=\int\psi f ,
\]
where unmarked integrals are over space-time and \(0\log0=0\).

\begin{lemma}\label{lem:rates}
For every fixed cutoff as above, \(m\le M\le1\) for small \(\eps\), and
\begin{equation}\label{eq:rates}
 \liminf_{\eps\downarrow0}\frac I\ell\ge(2-d)m,\qquad
 \limsup_{\eps\downarrow0}\frac H\ell\le dm+(n+2)\eta .
\end{equation}
\end{lemma}
\begin{proof}
The chain rule and integration by parts give
\[
 (\Delta-\partial_t)(v\log v-v)
   = f\log v + \frac{|\nabla v|^2}{v},
 \qquad
 I=-\int\psi f\log v+O_\psi(1).
\]
Indeed, after moving the derivatives onto \(\psi\), the remaining
integral is bounded because \(v\log v-v\) stays bounded on \(\supp\psi\).
In the \(\eps\)-neighborhood of \(F\), Lemma~\ref{lem:F} at radius
\(2\eps\) gives
\begin{equation}\label{eq:band}
 v\le C\eps^{2-d},\qquad |\nabla v|\le C\eps^{1-d},\qquad
 f\le C\eps^{-d}.
\end{equation}
The middle estimate uses the \(O(\eps^{-1})\) spatial derivative
norm of the mollifier in \(L^1\). In each integral against \(f\)
first integrate against the translated mollifier and then against
the source \(\mu\). For sources on \(F\), the translated mollifier
is supported where \(\psi=1\) and \eqref{eq:band} holds.
Since \(\operatorname{supp}\psi\Subset U\), all other contributing
sources lie in \(U\setminus F\) for small \(\eps\). Their total
mass is at most \(\eta\). For these sources
\(-\log v\) is bounded below and \(f\le C\eps^{-n-2}\).
These estimates give both limits and the claim about \(M\).
\end{proof}

\section{The contact inequality and the upper bound}\label{sec:area}

The key estimate is \(I/2\le H+o(\ell)\). The factor two comes
from the inequality for the slope at a supporting paraboloid.
To control large slopes we integrate over the opening \(a\).
Set
\[
 A=D_x^2v,\qquad
 L=\max\left\{a_0,\lambda_{\max}(A),-v_t,
                 \frac{|\nabla v|^2}{2v}\right\}.
\]
Here \(a_0\ge1\) is a sufficiently large fixed number.
For \(a\ge a_0\) define
\begin{equation}\label{eq:map}
 P_a(x,t)=\left(x-\frac{\nabla v}{a},\
 t+\frac va-\frac{|\nabla v|^2}{2a^2}\right).
\end{equation}

To interpret \eqref{eq:map}, fix \((y,b)\) and consider the graph
\[
 (x,t)\longmapsto a(b-t)+\frac a2|x-y|^2 .
\]
The vertex descends at speed \(a\). At the first contact from above
with the graph of \(v\), spatial tangency gives \(\nabla v=a(x-y)\)
and \(D_x^2v\le a\Id\), while the one-sided comparison in time gives
\(v_t\ge-a\). Solving the tangency and height equations for the
vertex \(y\) and the time \(b\) at which its height is zero gives
exactly \(P_a(x,t)\).

\begin{lemma}\label{lem:cover}
There is a bounded open set \(D\Subset\{t>t_0\}\) containing
\(\supp\psi\), independent of \(a,\eps\), for which
\[
 \supp\psi\subset P_a(D\cap\{L\le a\}).
\]
On \(\{L\le a\}\), the determinant \(J_a=\det DP_a\) satisfies
\begin{equation}\label{eq:product}
 0\le J_a=(1+v_t/a)\det(\Id-A/a)
 \le \left(1-\frac{f}{(n+1)a}\right)^{n+1}\le e^{-f/a}.
\end{equation}
\end{lemma}
\begin{proof}
Fix \((y,b)\in\supp\psi\) and follow the maximum over \(x\) of
\[
 t+\frac{v(x,t)}a-\frac{|x-y|^2}{2}
\]
from \(t_0\) to \(b\). The maximum is continuous because the uniform
bound on \(v\) confines all maximizers to a common compact ball. By
taking \(a_0\) large it starts below \(b\), and at time \(b\) the
competitor \(x=y\) gives a value above \(b\). At the first time of
equality, fix a maximizer \(x\). Spatial variation gives
\(y=x-\nabla v/a\) and \(A\le a\Id\). Comparison with \(y\)
gives \(|\nabla v|^2\le2av\). Looking back in time at this same
\(x\) yields \(1+v_t/a\ge0\). These are precisely the three
constraints needed for the covering. The displacements satisfy
\(|x-y|\le(2\sup v/a)^{1/2}\) and \(0\le b-t\le\sup v/a\),
so \(D\) can be fixed in advance.

Put \(p=\nabla v\), \(C=\Id-A/a\), \(b'=-\partial_t p/a\).
The derivative factors as
\[
 DP_a=\begin{pmatrix}\Id&0\\p^\top/a&1\end{pmatrix}
       \begin{pmatrix}C&b'\\0&1+v_t/a\end{pmatrix}.
\]
The factorization holds also when \(C\) is singular. The sum of
\(1+v_t/a\) and the \(n\) eigenvalues of \(C\) is
\(n+1-(\Delta v-v_t)/a=n+1-f/a\). The arithmetic-geometric mean
inequality for these nonnegative factors gives \eqref{eq:product}.
\end{proof}

\begin{remark}
If the spatial component is fixed, the cancellation above determines
a normalized time shift. Indeed, replace the second component by
\(t+B(v,p)\). On jets with \(A=0\) the determinant is
\(1+v_t DB(1,0)+DB(p\cdot\partial_t p/a,\partial_t p)\).
Prescribing \(1+v_t/a\) for arbitrary time and mixed derivatives
forces \(DB(1,0)=1/a\) and \(DB(p\cdot h/a,h)=0\).
In coordinates \((w,p)=(v-|p|^2/(2a),p)\), all derivatives of
\(B-w/a\) vanish on \(w>0\). The half-space is convex, so continuity
at the origin and \(B(0,0)=0\) give \(B=w/a\).
\end{remark}

\begin{lemma}\label{lem:loss}
For \(E_a=1-\bone_{\{L\le a\}}J_a\) one has
\begin{equation}\label{eq:X}
 0\le X_a:=\int_D\psi E_a\le \frac M a+C_\psi a^{-3/2}.
\end{equation}
The constant is independent of the smoothing scale.
\end{lemma}
\begin{proof}
By \eqref{eq:product}, \(0\le E_a\le1\). Apply the area formula with multiplicity to
Lemma~\ref{lem:cover}. Counting at least one preimage of each point
in the support gives
\[
 \int\psi\le\int_D(1-E_a)\psi(P_a),\qquad
 X_a\le\int_D(1-E_a)(\psi(P_a)-\psi).
\]
On the counted set the temporal displacement lies between zero and
\(v/a\). Taylor's formula therefore gives
\[
 \psi(P_a)-\psi=
 \frac{B_\psi}a+O_\psi\left(\frac{|\nabla v|^2+v^2}{a^2}\right),
 \qquad B_\psi=-\nabla\psi\cdot\nabla v+\psi_t v .
\]
Test \((\Delta-\partial_t)v^2=2vf+2|\nabla v|^2\) against a
nonnegative smooth cutoff equal to one on \(\overline D\) and
compactly supported above \(t_0\). Integration by parts gives
\[
 \int_D|\nabla v|^2=O_D(1),\qquad
 \int_D B_\psi=\int_D\psi(\Delta v-v_t)=M .
\]
Since \(\psi=\phi^2\), we have
\(|D_{x,t}\psi|\le C_\psi\sqrt{\psi}\).
By Cauchy--Schwarz and \(E_a^2\le E_a\),
\[
 \left|\int_D E_a B_\psi\right|
 \le C_\psi\left(\int_D\psi E_a^2\right)^{1/2}
           \left(\int_D(|\nabla v|^2+v^2)\right)^{1/2}
 \le C_\psi\sqrt{X_a}.
\]
It follows that
\[
 X_a\le M/a+C_\psi\sqrt{X_a}/a+C_\psi/a^2 .
\]
Absorbing half of \(X_a\) gives \(X_a=O_\psi(a^{-1})\).
Substitution proves \eqref{eq:X} with leading coefficient one.
\end{proof}

The leading coefficient in \eqref{eq:X} permits cancellation of the
only term whose integral in \(a\) diverges logarithmically.

\begin{proposition}\label{prop:integrated}
At each fixed cutoff,
\begin{equation}\label{eq:integrated}
 I/2\le Y:=\int\psi L\le H+O_\psi(\log(2+\ell)).
\end{equation}
\end{proposition}
\begin{proof}
The term \(M/a\) in \eqref{eq:X} has a divergent integral at
infinity. Subtract its density \(f/a\) from \(E_a\) before integrating.
Below the threshold \(L\) we know the whole loss, since the point is
excluded. Thus
\[
 \int_{a_0}^L(E_a-f/a)\dd a=L-a_0-f\log(L/a_0).
\]
Above the threshold, \eqref{eq:product} gives
\(E_a-f/a\ge1-e^{-f/a}-f/a\ge-f^2/(2a^2)\).
At \(a=L\) the nonnegative factors have sum \(n+1-f/L\), so
\(f\le(n+1)L\). The tail therefore costs at most
\(f^2/(2L)\le(n+1)f/2\).

For fixed \(\eps\) take a finite upper endpoint \(B>\sup_D L\).
Integrate \eqref{eq:X} from \(a_0\) to \(B\) after subtracting
\(M/a\). The upper error is integrable uniformly in \(B\), and the
two pointwise estimates give
\[
 Y\le\int\psi f\log L+O_\psi(1).
\]
Apply Jensen's inequality to \(L/f\) on \(\{f>0\}\) with probability
measure \(\psi f\dd x\dd t/M\). This choice removes the density from
the integral inside the logarithm and yields
\begin{align*}
 \int\psi f\log L
 &=H+\int_{\{f>0\}}\psi f\log(L/f)\\
 &\le H+M\log\left(\frac1M\int_{\{f>0\}}\psi L\right)
 \le H+M\log(Y/M).
\end{align*}
Lemma~\ref{lem:rates} gives \(H\le C_\psi(1+\ell)\)
and \(m\le M\le1\). First use \(\log x\le x/2\) to deduce
\(Y=O_\psi(1+\ell)\). Substituting this bound into the logarithm
gives the upper estimate in \eqref{eq:integrated}. The lower
estimate is the slope constraint in the definition of \(L\).
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:main}, upper bound]
If \(\udim\mu\le n+1\) the result is immediate. Otherwise choose
\(s\) as in Lemma~\ref{lem:F} with \(V\) the entire positive-time
region. Keeping the cutoff fixed, divide \eqref{eq:integrated}
by \(\ell=\log(1/\eps)\) and let \(\eps\downarrow0\).
By \eqref{eq:rates},
\[
 (2-d)m/2\le dm+(n+2)\eta .
\]
Now let \(\eta\downarrow0\) with \(F\) fixed. Since \(m>0\),
\(d\ge2/3\), or \(s\le n+4/3\). Let \(s\uparrow\udim\mu\).
Intersecting a sequence of full Borel carriers with dimensions
approaching the infimum gives a carrier at the bound itself.
\end{proof}

\section{A Cantor set with time-dependent absorption}\label{sec:clocks}

We construct the lower examples in one space dimension, in elapsed
time. At scale \(\lambda_j\) each piece of the absorbing set divides
into two pieces at distance approximately \(b\lambda_j\). A time
window of length \(\lambda_j^2\) allows a path to pass from one to
the other. We keep track of both the time of first contact and the
piece of the set on which it occurs.

Use \(b=2^{-18}\), \(P=26\), \(\rho=2^{-M}\), \(\lambda_j=\rho^{j-1}\),
and the compact set
\[
 C=\left\{-b\sum_{j\ge1} e_j\lambda_j:e_j\in\{0,1\}\right\}.
\]
Its length is zero. A word \(e\) of length \(k\) labels a piece
\(C_e\), with right endpoint obtained by completing the word by zeros.
At level \(j\) take an independent stationary process of open time
intervals of length \(\lambda_j^2\). In units of this length the
successive left endpoints have renewal spacing \(P+\mathrm{Exp}(1)\).
Let \(O_j\) denote the union of these intervals. Define the closed
targets
\[
 D_0=C\times\R,\qquad
 D_k=C\times\bigcap_{j=1}^k O_j^c,\qquad D_\infty=\bigcap_{k\ge1}D_k .
\]
An endpoint of a window is absorbing for its own level. For fixed
windows the switching times form a countable set. At any such time
strictly after launch the free position has a density. Hence almost
surely none of these positions belongs to \(C\).

The constants \(b\) and \(P\) control different errors. In the
units of level \(j\), the separation \(b=2^{-18}\) makes the two
exterior return densities close in total variation. In
Section~\ref{sec:pair} the error in the two return densities
is bounded by \(30Ab/\sqrt{\pi}\), where \(A<1.01\).
The choice \(P=26\) leaves at least \(25\) units of closed time
between successive windows. The first-passage density decays as
\(r^{-3/2}\) for large \(r\), so the contribution of earlier windows
is controlled by a convergent sum at lags \(kP-1\). This is the
source of the error \(\eta\) in \eqref{eq:steady}.

One construction uses independent two-sided rate-one Poisson processes
in the respective units. Accept a point if at least \(P\) units have
passed since the last accepted point. A gap longer than \(P\)
determines the state anew, so this construction from the infinite
past is stationary and uses only past proposals. The intensity of
accepted points is \(1/27\). At a fixed time the probability of an
open window with residual duration in \(\dd h\) is \(\dd h/27\) on
\(0<h<1\). Reflection preserves the distribution of the intervals.
Indeed the stationary renewal process has a length-biased gap at the
origin, a uniform location in that gap and independent ordinary
spacings on either side. Reflection of the onsets followed by a
translation by one unit therefore gives the same law.

\begin{figure}[tb]
\centering
\begin{tikzpicture}[x=.91cm,y=.76cm,>=Stealth,font=\small]
\draw[->,thin] (0,-.52)--(10.15,-.52) node[right]{\(t\)};
\foreach \y/\lab in {2.55/1,1.55/2,.55/3}{
 \node[left] at (-.12,\y) {level \(\lab\)};
 \draw[ink,line width=1.35pt] (0,\y)--(9.98,\y);
}
\foreach \a/\b/\y in {1.3/3.8/2.55,6.45/8.95/2.55,0.2/1.2/1.55,3.3/4.3/1.55,6.0/7.0/1.55,9.0/10.0/1.55,0.85/1.35/.55,2.45/2.95/.55,4.15/4.65/.55,5.85/6.35/.55,7.55/8.05/.55,9.25/9.75/.55}{
 \draw[white,line width=3pt] (\a,\y)--(\b,\y);
 \draw[accent,thin,densely dotted] (\a,\y)--(\b,\y);
 \fill[ink] (\a,\y) circle (1.3pt) (\b,\y) circle (1.3pt);
}
\foreach \x/\y/\l in {2.1/2.55/0,3.99/1.55/1,4.46/.55/2,5.32/3.02/3}{
 \draw[accent,dashed] (\x,-.52)--(\x,\y);
 \fill[accent] (\x,\y) circle (2pt);
 \node[below] at (\x,-.57){\(\tau_{\l}\)};
}
\draw[->,accent] (2.18,2.67) to[bend left=19] (3.93,1.72);
\draw[->,accent] (4.05,1.47)--(4.4,.69);
\draw[->,accent] (4.56,.67) to[bend right=9] (5.36,2.87);
\end{tikzpicture}
\caption{Successive contacts on one path, with time scales compressed.
Solid segments are absorbing. The contact at \(\tau_2\) satisfies the
first two levels and lies in a window of level three.}
\label{fig:windows}
\end{figure}

Let \(q=1+\theta\). A factor \(1-\gamma\) of contraction at each
generation will give the exponent
\begin{equation}\label{eq:s}
 s=2-\frac{\log(1-\gamma)}{M\theta\log2}.
\end{equation}
We use the following two choices of parameters. The entries in the
last column are strict lower bounds, as shown in
Appendix~\ref{app:check}.
\begin{center}
\renewcommand{\arraystretch}{1.42}
\setlength{\tabcolsep}{8pt}
\begin{tabular}{@{}clcccc@{}}
\toprule
Row & Pole & \(M\) & \(\theta\) & \(\gamma\) & \(s-2\) exceeds\\
\midrule
I & Fixed & \(43\) & \(5/2^{19}\) & \(\dfrac{68171701}{10^{15}}\) & \(1/4170\)\\[4pt]
II & Arbitrary & \(66\) & \(2^{-21}\) & \(\theta/560\) & \(1/26000\)\\
\bottomrule
\end{tabular}
\end{center}

Let \(\tau_k\) be the first hitting time of \(D_k\) for a particle
started at time zero outside \(C\), independently of the clocks. Figure~\ref{fig:windows}
illustrates how the times change when a level is added.
Given all the clocks, let
\(f_{k,e}(t)\dd t\) be the probability of a hit at time \(t\) in
\(C_e\), \(|e|=k\). Extend by zero to negative times. Write
\begin{equation}\label{eq:energy}
 \mathcal E_k=\E_{\mathrm{clocks}}\sum_{|e|=k}\int_\R f_{k,e}(t)^q\dd t .
\end{equation}
The empty word at level zero records just the first hitting time of
\(C\). For instance, from \(x=1\) this time has density
\begin{equation}\label{eq:ray}
 p_z(t)=\frac{z}{\sqrt{4\pi t^3}}e^{-z^2/(4t)},\qquad z=1,\quad t>0 .
\end{equation}
We use the same formula for the time of hitting a point at distance
\(z>0\). In particular \(\mathcal E_0\le4\) from \(1\).

\begin{proposition}\label{prop:power}
For either row, if the level-zero law has a density of finite
\(\mathcal E_0\), all the densities in \eqref{eq:energy} exist and
\[
 \mathcal E_k\le(1-\gamma)\mathcal E_{k-1}\qquad(k\ge1).
\]
\end{proposition}
We prove the proposition in Section~\ref{sec:transfer}. We first need
a return estimate that holds even after fixing all the clocks.

\begin{lemma}\label{lem:anchor}
Test levels \(m,\ldots,k\), allowing \(k=\infty\), and write
\(L=\lambda_m\). Starting at \(x\in C\) at any time, the chance of
returning to \(x\) at an absorbing time within \(5L^2\) is at least
\(2^{-12}\). From \(y\in\R\) the delay \(D\) to the target satisfies
\begin{equation}\label{eq:laplace}
 \E(1-e^{-D/H^2})
 \le\min\{1,2^{16}(L+\dist(y,C))/H\},\qquad H>0 .
\end{equation}
Both assertions hold with time reversed and for any nonempty compact
spatial set in place of \(C\).
\end{lemma}
\begin{proof}
Translate the start to zero and scale \(L\) to one. There is a unit
interval in \([1,5]\) missing the largest opening, since at most
one such window meets this range. Subdivide into \(B=\rho^{-2}\)
closed intervals. The next level excludes at most \(3(B/P+2)\)
of them, so retain \(B/2\) and repeat inside each retained interval.
After a finite list we can continue without exclusions. The probability
\(\sigma\) given by equal weights satisfies
\(\sigma(I)\le6|I|^{3/4}\) for \(|I|\le1\).
Indeed, for \(B^{-j-1}\le v=|I|\le B^{-j}\) the mass is at most
\((vB^{j+1}+2)(2/B)^{j+1}\). With
\(a=\log_B(B/2)>3/4\) and \(1\le w=vB^{j+1}\le B\), use
\(w+2\le3B^{1-a}w^a\).

Regard \(\sigma\) as a probability on the fiber \(\{x\}\times[1,5]\). Its future heat
potential at the start is at least \(1/\sqrt{20\pi}>1/9\).
Everywhere it is less than \(257\). In fact lags larger than one
contribute at most one and the shells \((2^{-j-1},2^{-j}]\)
contribute at most \(6\sqrt2\,2^{-j/4}\) each. The same summable
estimate gives continuity. In the normalization \(L=1\), the
support of the measure ends by time \(5\). Its future potential
therefore vanishes at time \(6\). Stop at the first hit of the
support or at time \(6\), using exhaustion as in Lemma~\ref{lem:F}.
The probability of a hit by time \(5\) is at least
\(1/(9\cdot257)>2^{-12}\). Scaling back gives the interval of
length \(5L^2\) in the statement.

Use trials of duration \(5L^2\), returning freely to the anchor after
each unsuccessful trial. There are at most \(2^{12}\) trials in
expectation. For a free return from distance \(z\) the transform at
\(H^{-2}\) is \(e^{-z/H}\) by \eqref{eq:ray}. Thus a trial including
the free return costs at most \(5L^2/H^2+4L/H\) in expected Laplace
defect, using the unconditional mean displacement at \(5L^2\).
Sum over trials by \(1-e^{-u-v}\le(1-e^{-u})+(1-e^{-v})\), adding
a first free trip from \(y\) to a nearest anchor. This proves
\eqref{eq:laplace} for \(H\ge L\), and the remaining case is automatic.
In particular all these hits are finite almost surely.
\end{proof}

\section{The two-point estimate}\label{sec:pair}

Rescale the newest window to length one and consider the two
points \(0\) and \(-b\). During each window a particle can pass
through either point. If it arrives with residual open time \(h\),
it moves freely for time \(h\) and then runs until it first hits
the static pair. We call this a release followed by an attempt.
An attempt in a later window initiates a new release. The first
attempt in a closed interval is exactly the first permitted hit.

There are two competing effects. Immediately after a window closes,
the returning particles have a high density in time. On the other
hand, the split between the two points lowers the sum of the
\(q\)-powers of the two densities. We compare these effects by
differentiating in \(q\) at one, where the total mass is conserved.

\begin{lemma}\label{lem:pair}
For incoming densities of sum \(f\), independent of this clock, let
\(T_0,T_1\) denote the two outgoing densities conditional on the clock.
Then
\begin{equation}\label{eq:pair}
 \left(\E\int(T_0^q+T_1^q)\right)^{1/q}
 \le\left(1-\frac{g\theta}{27q}\right)\norm f_q,\qquad
 g=\frac{205}{1000}-\frac{\theta}{2}(1024+6\cdot27).
\end{equation}
\end{lemma}

We first compute the response to unit input per unit time at \(0\)
on the whole line. Denote
the Gaussian density in dimension one by \(g_h(z)=W(z,h)\).
Let \(r>0\) be the time since closure. On the exterior ray adjacent
to the release point, the density of the first static attempt is
\[
 B_h(r)=\int_0^\infty g_h(z)p_z(r)\dd z
       =\frac{\sqrt h}{2\pi\sqrt r(h+r)} .
\]
On the opposite exterior ray replace \(g_h(z)\) by \(g_h(z+b)\).
Inside the interval of length \(b\), the density at either endpoint
is at most
\begin{equation}\label{eq:pocket}
 \frac{2\pi}{b^2}\sum_{m\ge1}m e^{-m^2\pi^2r/b^2}
 \le\frac{8b^2}{\pi^3r^2}.
\end{equation}
Indeed differentiate the sine expansion of the Dirichlet heat kernel
at the endpoint and use \(e^{-x}\le 2/x^2\) and
\(\sum m^{-3}<2\).
The probability of another release is bounded by the probability of
missing the original point for \(25\) time units after closure. Using
\eqref{eq:ray} and the mean absolute Gaussian displacement gives
\(2\sqrt h/(5\pi)<1/7\). In particular the procedure terminates.

Put \(c_-=13,\ c_+=12\) and define
\[
 S_\pm(r)=\sum_{k=1}^{12}(r+kP)^{-3/2}
               +\frac{2}{P\sqrt{r+c_\pm P}} .
\]
These bound the infinite sum from below and above by integral
comparison. In any window let \(a(h)\) be the sum of both release
densities, including arrivals from earlier windows. Then
\begin{equation}\label{eq:steady}
 \begin{split}
 1\le a(h)\le A=(1-\eta)^{-1}<1.01,\qquad
 \eta={}&\frac{2S_+(-1)}{3\pi}\\
 &+\frac{16b^2}{\pi^3}\left((P-1)^{-2}+\frac1{P(P-1)}\right).
 \end{split}
\end{equation}
In fact the \(k\)-th earlier closure is at distance at least \(kP-1\).
An upper bound \(A\) on earlier releases yields at most \(A\eta\)
on returns by \eqref{eq:pocket} and
\(\int_0^1B_h(r)\dd h\le r^{-3/2}/(3\pi)\). Add one for direct
input, first starting a finite number of windows in the past, then
taking the monotone limit.

Use the law at a typical closure, denoted by \(\E_*\). Under this
law the preceding and following spacings are ordinary independent
renewal spacings. A cycle goes from this closure to the next, and
its mean length is \(27\). For a stationary nonnegative density the
mean per unit time equals \(1/27\) times its mean integral over this
cycle. To see this, integrate over the gap containing zero with its
length-biased law and average the uniform location in the gap.
We shall also use conservation of mean mass under a stationary
transport. For a nonnegative random measure on pairs of times
stationary under simultaneous translation, the expected mass sent
from \([0,1)\) equals that received there. Partition the other axis
into integer translates of this interval and translate each summand.
For a transport between renewal cycles the same argument uses shifts
of the cycle index under \(\E_*\).

Write \(F\) and \(R\) for the output densities at \(0\) and \(-b\)
under steady input. Both vanish during a window. At time \(r\) after
closure we compare each of the two endpoint kernels with \(B_h\),
keeping the actual release times and weights. The resulting pair is \((1+J,J)\).
Let
\[
 j(r)=\int_0^1B_h(r)\dd h
      =\frac{r^{-1/2}-\arctan(r^{-1/2})}{\pi},\qquad
 \Psi(u)=(1+u)\log(1+u)+u\log u .
\]
The \(k\)-th earlier closure is at distance \(kP+D_k'\), where
\(D_k'\ge0\) and \(\E_*D_k'=k\). Introduce
\begin{align*}
 L_*(r)&=j(r)+(1-1/P)S_-(r)/(3\pi),\\
 U_*(r)&=A\big(j(r)+S_+(r)/(3\pi)\big),\\
 Z(r)&=\sum_{k\ge1}\big(j(r+kP)-j(r+kP+D_k')\big).
\end{align*}
The integral formula \(j(r)=\pi^{-1}\int_0^{1/\sqrt r}w^2/(1+w^2)\dd w\)
and \eqref{eq:steady} give
\[
 j\le J\le U_*,\qquad J\ge L_*-Z,\qquad
 \E_*Z\le\sum_{k\ge1}\frac{k}{2\pi(kP)^{5/2}}
           <\frac{17}{12\pi P^{5/2}} .
\]
For \(t\ge P\) we used \(1/(1+1/t)\ge1-1/P\) in the integral
formula for \(j(t)\). The last estimate follows from
\(j'(t)=-1/(2\pi t^{3/2}(1+t))\) and \(\E_*D_k'=k\).
The first four terms and an integral bound the sum of \(k^{-3/2}\)
by \(17/6\).

Let \(B_*(r)=[-2-\log(j(r)(1+j(r)))]_+\).
Convexity bounds \(\Psi(J)\) by the larger endpoint value on
\([L_*,U_*]\). If \(J<L_*\), integrate
\(\Psi'(u)=2+\log(u(1+u))\) from \(J\) to \(L_*\), using \(J\ge j\)
and \(L_*-J\le Z\). Every closed phase lasts at least \(25\) time
units, so for \(0<r<25\) we obtain
\begin{equation}\label{eq:proxy}
 \E_*\Psi(J)\le\max\{\Psi(L_*),\Psi(U_*)\}
                   +\frac{17B_*}{12\pi P^{5/2}} .
\end{equation}
The integrals of these two terms over \(b^2\le r\le25\) are at
most \(-0.2183138\) and \(0.0120801\), respectively. We give the
finite interval calculation in Appendix~\ref{app:check}.

It remains to pass from the comparison pair \((1+J,J)\) to
\((F,R)\). The integrated loss on displacing one exterior ray equals the
probability of landing in the interval between the two points. The
interior attempts restore exactly this mass, possibly at the other
label. Thus the summed absolute error per release is at most
\(2b/\sqrt{4\pi h}\). Integrating against \(a(h)\) and transporting
the error from releasing to receiving cycles gives a mean at most
\(2Ab/\sqrt\pi\) per cycle.

At ages \(r\le1\) each actual density is at most
\(1+A\eta+2A/(\pi\sqrt r)\). For the newest closure, bound the
Gaussian by \(1/\sqrt{4\pi h}\), use the two half-line hitting
densities of the chosen point and integrate in \(h\). Older
closures contribute at most \(A\eta\). Thus each density is bounded
by \(2/\sqrt r\), and even by \(1/\sqrt r\) when \(r\le b^2\).
For \(r\ge1\) the ray and interval bounds give an upper bound of two.
These estimates hold also for the comparison pair. In the range
\(b^2\le r\le25\) each label receives at least
\[
 \int_{1/2}^1\int_0^{\min(1,\sqrt r)}
       \frac1{12}\frac{z}{8r^{3/2}}\dd z\dd h
       =\frac{\min(1,r)}{384r^{3/2}}>10^{-5}
\]
by the exterior rays, since \(g_h(z+b)>1/12\) there. The absolute
derivative of \(u\log u\) on \([10^{-5},2^{19}]\) is less than 15.
Replacing the comparison pair on this range costs at most
\(30Ab/\sqrt\pi<0.0000649\). On \(0<r<b^2\) direct integration
of \(2r^{-1/2}\log(r^{-1/2})\) costs at most
\(4b(1+18\log2)<0.0002057\).

The remaining ages \(r\ge25\) have nonpositive signed contribution.
Indeed let \(j_b\) denote the displaced exterior integral averaged
over \(h\). Since \(\int_0^\infty z(g_h(z)-g_h(z+b))\dd z\le b/2\),
\[
 j-j_b\le b r^{-3/2}/(4\sqrt\pi),\qquad
 j\ge r^{-3/2}/(6\pi),\qquad j_b\ge(1-3b)j .
\]
Each interior contribution in \eqref{eq:pocket} is at most \(6b^2j\).
Applying these estimates at every closure, irrespective of which
point supplied the release, gives
\[
 F-1\le\frac{A(1+6b^2)}{1-3b}R\le\frac32 R,\qquad
 R\le\frac{A(1+6b^2)}{3\pi}\left(\frac1{125}+\frac{2}{5P}\right)
       <\frac1{16}.
\]
Now \(F\log F\le(1+3/32)3R/2\) and \(R\log R\le-R\log16\).
Combining all ranges yields
\begin{equation}\label{eq:gain}
 \E_*\int_{\mathrm{cycle}}(F\log F+R\log R)\dd t<-0.205 .
\end{equation}

\begin{proof}[Proof of Lemma~\ref{lem:pair}]
Conservation of mean mass gives \(\E(F(0)+R(0))=1\).
For \(0\le z\le1/4\), \(u^{1+z}\log^2u\) is bounded by one on
\([0,1]\) and by \(16u^{7/4}\) on \([1,\infty)\). The bound
\(2/\sqrt r\) on the first closed unit gives integral at most
\(1024\) for the sum of the two second derivatives. At later ages
\(u\le2\) gives a sum at most six. Taylor's formula in the exponent,
\eqref{eq:gain} and the cycle formula imply
\[
 \E(F(0)^q+R(0)^q)\le 1-g\theta/27 .
\]

For input at the front let \(K_i(s,\dd t)\) be the output kernel
to label \(i\), conditional on the clock. The output of Lebesgue
input has density \(a_i=F,R\), respectively. Disintegrate
\(\dd s\,K_i(s,\dd t)\) over \(a_i(t)\dd t\). Jensen's inequality
bounds the integrated \(q\)-power for input \(f\) by
\[
 \sum_i\int f(s)^q\dd s\int a_i(t)^{q-1}K_i(s,\dd t).
\]
After expectation the coefficient is constant in \(s\) and equals
\(\E\sum_i a_i(0)^q\) by stationary transport. Finally the kernel
for staying on the starting side dominates the one for crossing,
as measures in the output time. After first reaching the midpoint,
reflection gives equal probabilities to either side at each time,
and before reaching it only the starting side is possible.
For a split input, the sum of the two outputs is unchanged and
each output lies between the pure-input extremes. Convexity gives
the same bound. Take the \(q\)-th root and use concavity.
\end{proof}

\section{First hits under several time constraints}\label{sec:kernel}

At step \(k\), divide space by \(\lambda_k\) and time by
\(\lambda_k^2\). All time densities acquire the same norm conversion
on input and output. We keep the letter \(C\) for the rescaled set.
There is one group \(U_e\) for each prefix of length \(k\). Its
diameter is at most \(\xi=b\rho/(1-\rho)\). Two siblings have
representatives at distance \(b\), and the distance between different
parents is at least \(G=b/\rho-1\) by summing the tail after the first
differing digit.

We shall compare first hits for different lists of clocks. The input
is a time density in each group, accompanied at each time by any
probability distribution of locations in that group. The norm
\(\norm{\cdot}_p\) in this and the next section uses counting measure
on labels, Lebesgue measure on time, and probability on the clocks.
The input can depend on all older clocks and is independent of the
newest one.

\begin{lemma}\label{lem:list}
Let \(S_\ell\) retain only input in a window of level \(k\) and run it
to the first hit satisfying levels \(\ell,\ldots,k\). With
\(L=\rho^{-(k-\ell)}\), the conditional output has time densities and
\begin{equation}\label{eq:strong}
 \norm{S_\ell f}_{3/2}\le2^{100}L^4\norm f_{3/2}.
\end{equation}
The estimate holds for positive subkernels, for groups replaced by
their representatives, and for separate sibling pairs run in isolation.
\end{lemma}
\begin{proof}
A small probability of delay alone gives no control over the
concentration of the eventual hitting time. We will bound the
output from unit input in each group and then integrate the
resulting weight against the hitting law of a single particle.
Both estimates use the following spatial counting bounds.

At radius \(v\le1\) each \(U_e\) admits a cover with at most
\(4v^{-1/8}\) centers in that group. Subdivide until
\(\xi\rho^j\le v\) and use \(2^j\) pieces. For one point per group,
an interval of radius \(R\ge1\) contains at most \(64R^{1/8}\)
points. If the first varying digit is \(i\), then
\(2R\ge b\rho^{i-k}/2\), and the number is at most
\(2^{k-i+1}\le2(4R/b)^{1/M}\). Hence, for any choice \(x_e\in U_e\),
\begin{equation}\label{eq:count}
 \begin{aligned}
 \sum_e e^{-|x_e-y|^2/(256D)}&\le 2^{12}D^{1/16} &&(D\ge1),\\
 \sum_e g_D(y-x_e)&\le4D^{-1/2} &&(0<D\le1).
 \end{aligned}
\end{equation}
For the first estimate use shells of width \(16\sqrt D\) and
\(\sum_{j\ge0}(j+1)e^{-j^2}\le4\). For the second separate the two
last digits into two families of spacing at least one and compare
the Gaussian sums with their integrals. The latter comparison also
gives \(\sum_e g_{D+4r}(y-x_e)\le4D^{-1/2}\) for \(0<D,r\le1\).

Fix a realization of the clocks. Put \(\delta(y)=\dist(y,C)\) and write
\(p(s,x;t,y)\) for the transition density with killing on the listed
target. It is dominated by \(g_D(y-x)\), \(D=t-s\). For input
at \(x\in C\) during a newest window and \(D\ge1\) we claim
\begin{equation}\label{eq:survive}
 p(s,x;t,y)\le2^{30}L^2(1+\delta(y))^{3/4}D^{-5/4}
                   e^{-|x-y|^2/(16D)} .
\end{equation}
Split the path into thirds. By \eqref{eq:laplace} and
\(1-e^{-1}>1/2\), survival through the first third has probability
at most \(2^{18}L/\sqrt D\). Integrating the last third backwards
gives at most \(2^{18}(L+\delta(y))/\sqrt D\), since a Brownian
bridge reversed in time avoids precisely the reversed target.
The middle density is bounded by \(D^{-1/2}\). Raise this product
estimate to power \(3/4\) and the free bound to power \(1/4\).
This proves \eqref{eq:survive}, since \(L\ge1\).

Inject one unit per group per unit time whenever the newest level is
open. At a deterministic time \(a\) the density of surviving particles
satisfies
\[
 u_a(y)\le 2^{48}L^2(1+\delta(y))^{3/4}.
\]
For elapsed times below one integrate \(4D^{-1/2}\). For the rest
sum \eqref{eq:survive} by \eqref{eq:count} and use
\(\int_1^\infty D^{-5/4+1/16}\dd D=16/3\).
The bounds allow arbitrary distributions of the input locations.

To estimate the output in a given group, merge the open intervals
of the listed levels. Distinct right
endpoints of the resulting intervals are at least one apart. At an
absorbing time \(t\) write \(v(t)=\min(1,t-a)\), where \(a\) is the
last such endpoint. Omit the countable switches, which have zero
mass. On the last interval of length \(v=v(t)\) the set is static
and there is no injection. From \(y\) in a complementary gap only
its two endpoints can be hit first. By \eqref{eq:ray} the static
density of hitting group \(U_e\) at duration \(v\) is at most
\[
 4v^{-1}e^{-\dist(y,U_e)^2/(8v)} .
\]
This argument on the countably many closed phases gives absolute
continuity. For unit input, integrate against \(u_{t-v}\). Absorb the
polynomial by \((1+w)^{3/4}\le4e^{w^2/(16v)}\) with
\(w=\dist(y,U_e)\). A cover at radius \(\sqrt v\) bounds the remaining
Gaussian by twice the sum of \(e^{-|y-c|^2/(32v)}\) over its centers.
Each integrates to at most \(11\sqrt v\). Thus the output per group is
\begin{equation}\label{eq:row}
 A_e(t)\le2^{60}L^2 v(t)^{-9/16}.
\end{equation}

Now consider a single particle starting at \((x,s)\) with time \(h\)
remaining in the newest window.
For its output time \(t\), still conditional on the clocks, we need
\begin{equation}\label{eq:column}
 \E_{x,s}\big[v(t)^{-9/32}\big]\le 2^{60}L^2(1+h^{-1/2}).
\end{equation}
The part with \(v=1\) costs at most one. Consider an endpoint \(a>s\)
and put \(D=a-s,\ r=t-a\in(0,1)\), stopping the integral at the next
opening. There is at most one endpoint with \(D<1\), and \(D\ge h\).
The free density \(g_D\) at \(a\) gives at most
\(2^{12}D^{-1/2}r^{-9/16}\) for the total output density. Indeed
sum the static bounds over the covers of radius \(\sqrt r\).
Convolution with \(e^{-|y-c|^2/(16r)}\) gives
\(4\sqrt{\pi r}\,g_{D+4r}(x-c)\). Apply the Gaussian sum bound once
for each of at most \(4r^{-1/16}\) center indices.

For \(D\ge1\) use \eqref{eq:survive} at \(a\) and absorb the
polynomial as in \eqref{eq:row}. The integral of the two exponential
factors is bounded by
\(11\sqrt r\, e^{-|x-c|^2/(48D)}\) by completing the square.
Summing over the centers gives total density at most
\[
 2^{54}L^2D^{-5/4+1/16}r^{-9/16}.
\]
The separated sum in \(D\) is at most \(1+16/3\). With the weight
\(r^{-9/32}\) the integral in \(r\) is \(32/5\). These bounds
give \eqref{eq:column}.

To combine the two estimates, take \(p=3/2\). Disintegrating the
unit input as in
Lemma~\ref{lem:pair} gives
\((S_\ell f)_e^p\le A_e^{p-1}(S_\ell f^p)_e\).
Using \eqref{eq:row} and \eqref{eq:column}, the coefficient of an
incoming \(f^p\) is at most \(2^{90}L^3(1+h^{-1/2})\) on the open
phase. Its average uses the subprobability \(\dd h/27\), since
the input is independent of this clock. Taking the \(p\)-th root
gives \eqref{eq:strong}. Each bound is preserved
under restriction of the kernel. The counting and return estimates
also hold at the representatives and for a single isolated pair.
In the latter case sum the inequalities for the separate pairs.
\end{proof}

\section{Contraction of the conditional densities}\label{sec:transfer}

There are two sources of error. A particle may reach a different
pair, or hit a different point within its own group. Also, while the
particle is moving, a window at an older level may open. We estimate
the spatial errors first, with only level \(k\) in force.

We take the norm of a signed measure to be its total variation.
For coupled laws this gives an upper bound of twice the probability
of a mismatch. At every hit we record the time and the length-\(k\)
label. Consider successively the isolated pair of representatives
belonging to the incoming parent, all the representatives, and the
whole set \(C\).

\begin{lemma}\label{lem:couple}
At each fixed incoming time and position, after averaging over the
newest clock, the variations between consecutive conditional output
laws are bounded by
\begin{equation}\label{eq:couple}
 b_1=\frac{2}{27G},\qquad
 b_2=\frac{2048\xi}{26}(2+1/b),
\end{equation}
respectively. These are bounds on the mean of the variations.
\end{lemma}
\begin{proof}
For the first comparison use the same particle up to a mismatch.
From a release at \(x\) let \(Y\) be the placement after the residual
time \(h\). A foreign point cannot be hit before \(x\) unless the
path reaches distance \(G\) first on the side of \(Y\).
The interval hitting formula bounds the probability by
\(\min(1,|Y-x|/G)\). Its mean is at most \(2\sqrt{h/\pi}/G\).
Conditional on an open start, the initial mean of \(\sqrt h\) is
\(2/3\), and all later releases together have expected count at most
\(1/6\) by the geometric bound in Section~\ref{sec:pair}. Summing
along the isolated trajectory gives cost at most
\(4(2/3+1/6)/(27\sqrt\pi G)<b_1\).

For the second comparison we first claim that the laws of the next
static attempt from a point in a group and from its representative
have variation distance at most
\begin{equation}\label{eq:gap}
 256\xi(h^{-1/2}+1/b).
\end{equation}
This comparison includes the entire time distribution. At closure
discard placements inside the group hulls in the compact system.
Their mass is at most \(16\xi/\sqrt h\), by integrating the Gaussian
over bands of radius \(\xi\) in the two separated families.
The remaining finite gaps correspond to the gaps between consecutive
representatives. For a left exit translate each gap to align its
left endpoint with the representative endpoint. The Gaussian mean
changes by at most \(2\xi\), including the incoming location error.
On the common parts the total cost is at most \(4\xi\norm{g_h'}_1\).
Indeed, integrate the absolute derivative over shifts in
\([-2\xi,2\xi]\) and use disjointness of the representative gaps.
Unmatched parts are within \(2\xi\) of the right ends. For either
Gaussian the integrated cost is at most \(32\xi/\sqrt h\) by the
same band bound with radius \(4\xi\).

On each common part use identical Brownian increments. The events
of exiting on the left are nested. Their hit times agree when both
occur. A discrepancy requires hitting the nearer right end and
then crossing to the left before the farther right end. Its
probability is at most \(2\xi/(b-2\xi)\le4\xi/b\) by the interval
formula. Repeat with right alignment for a right exit. A ray requires
only the translation of its finite end. Summing these errors and
using \(\lVert g_h'\rVert_{L^1(\R)}=(\pi h)^{-1/2}\)
gives \eqref{eq:gap}.

At each attempt couple time and group maximally. After a match in
another window sample the compact location by disintegration and
repeat. The expected sum of the costs before the first discrepancy
is bounded by the sum along the unmodified point process. To average
this sum for one fixed input location, send a steady unit input to
its representative and count releases at \emph{all} representatives.
Their summed density in each window is at most two. In fact, from
a closure placement \(y\) the total static density at duration \(r\)
is at most \(\delta_0(y)r^{-3/2}\), where \(\delta_0\) is distance
to the point array. Survival for \(r/2\) is at most
\(\delta_0(y)/\sqrt r\) by reflection, and the two endpoint
densities during the remaining \(r/2\) sum to at most \(1/r\) by
maximizing \eqref{eq:ray}. Since \(\E\delta_0(Y)\le\sqrt{2h}\),
the coefficient of earlier releases in the induction is at most
\[
 \frac{2\sqrt2}{3}\sum_{i\ge1}(iP-1)^{-3/2}<1/2.
\]
This proves the asserted density bound by starting in the finite
past as in \eqref{eq:steady}. Stationary transport from the input
time to each release now bounds the averaged sum by integrating
\eqref{eq:gap} against \(2\dd h/27\). Even counting both marginals
this gives at most \(b_2\).
\end{proof}

We now impose the older constraints on the same Brownian path.
At the actual hit at stage \(k-1\) all earlier levels are closed.
Run to the first contact accepted by level \(k\).
More generally, after a run testing \(m,\ldots,k\), if any index
below \(m\) is open at the contact, take the smallest such index
\(\ell\) and resume with \(\ell,\ldots,k\). Otherwise stop. Each index
decreases strictly. At the start of a run all levels below its
smallest index are closed.

The first admissible hit for a longer list cannot precede the first
one for its sublist. Induction therefore identifies each successive
contact with the first hit for its current list from the original
start. The final contact is exactly \(\tau_k\). In particular the
kernel of paths ending with oldest index \(\ell<k\) is a subkernel
of \(S_\ell\). A correction is possible only if level \(k\) was
open at the original contact.

\begin{lemma}
For nonnegative time densities\label{lem:chain} supported on starts with all older
levels closed and measurable at each time with respect to their past,
the kernel of visits to \(\ell<k\) has \(L^1\) bound
\begin{equation}\label{eq:chain}
 b_0(65537\rho)^{k-\ell},\qquad b_0=\frac{3}{27\cdot65537}.
\end{equation}
The same estimate holds for the subkernel of paths whose final
list starts at level \(\ell\).
\end{lemma}
\begin{proof}
Use the joint filtration of Brownian motion and the proposal
processes. For a run with indices \(m,\ldots,k\) lasting \(D\), a
newly open level \(\ell<m\) requires a proposal while it runs. Given
the initial history, the future proposals of that level are
independent of the increments determining the run. The probability
of a proposal is \(\E(1-e^{-D/\lambda_\ell^2})\), in original units.
By \eqref{eq:laplace} it is at most \(65536\rho^{m-\ell}\).
The bound remains conditional at each new stopping time by the
strong Markov property.

For the first run we use a smaller coefficient. The probability
that it starts open is \(1/27\), by independence of the new clock.
In units of level \(k\) set \(v=\lambda_k/\lambda_\ell\).
A release from \(x\) with residual duration \(h\) and placement \(Y\)
requires at most this duration plus the free return time to \(x\).
The expected defect at rate \(v^2\) is bounded by
\[
 hv^2+\E(1-e^{-v|Y-x|})\le v^2+2v/\sqrt\pi .
\]
Each release point belongs to \(C\). The chance of a further
release is therefore at most \(1/7\) by the return estimate in
Section~\ref{sec:pair}, so the expected number of legs is at most \(7/6\). Thus the first edge
costs at most \(3\rho^{k-\ell}/27\). Multiply conditional bounds
along each decreasing chain. The sum over all subsets of the
\(k-\ell-1\) intermediate indices gives
\((3/27)\rho^{k-\ell}(1+65536)^{k-\ell-1}\). Integrate against the
incoming densities to obtain \eqref{eq:chain}.
\end{proof}

To apply Lemma~\ref{lem:chain}, we must choose conditional
densities that depend only on past proposals.
For fixed older clocks the time law up to \(t\), restricted to any
spatial Borel interval, is determined by proposals through \(t\).
This follows by integrating the stopping event over the independent
Brownian paths. When the time marginal is absolutely continuous,
take left difference quotients over \((t-1/j,t]\) on a countable
generating family of spatial intervals, including the group labels.
By differentiation, the limits are the required joint densities
for almost every time and clock. Normalize them by the time density
where positive to recover the conditional distribution of the
location. For instance one can take rational half-lines and their
right-continuous distribution function. On inconsistent or null
inputs use a fixed point in the group. This chooses the densities
and location probabilities measurably from the past alone. We can
set densities to zero whenever a required older level is open.
Taking positive powers preserves these properties.

\begin{proof}[Proof of Proposition~\ref{prop:power}]
At the inductive step split each parent density into its two
length-\(k\) parts and use the conditional positions just constructed.
The sum of the two \(q\)-powers is bounded by the parent power.
Strong Markov at the old hit, first for fixed clocks, gives the
continuation kernels above. The isolated outputs have norm at most
\((1-g\theta/(27q))\mathcal E_{k-1}^{1/q}\) by
Lemma~\ref{lem:pair}, conditioning on the older clocks.

The absolute variation kernel comparing the isolated output with
the compact single-level output has \(L^1\) bound \(b_1+b_2\).
It vanishes on closed starts and is dominated on open starts by
the sum of those two kernels. Thus by Lemma~\ref{lem:list} its
\(p=3/2\) norm bound is \(2^{101}\). The positive correction kernel
ending at \(\ell<k\) has bounds \eqref{eq:chain} and
\(2^{100}\rho^{-4(k-\ell)}\). These dominations also give absolute
continuity of the new output, since the immediate part retains
the input density.

For any of these positive operators \(S\) with bounds \(B_1,B_p\)
put \(\alpha=3/q-2\), so \(1/q=\alpha+(1-\alpha)/p\).
Apply Hölder first to the kernel with
\(f=(f^q)^\alpha(f^{q/p})^{1-\alpha}\) and then on the joint
output space. This gives
\[
 \norm{Sf}_q\le B_1^\alpha B_p^{1-\alpha}\norm f_q .
\]
Both powers used as input are adapted, as required for the first
bound. In particular no uniform estimate conditional on the future
of an older proposal process is needed.

Put \(c=101/100,\ z=c\,65537\rho\). For both parameter rows,
\(b_1+b_2>2^{-70}\), \(b_0>2^{-21}\), and
\(\max(171,5M)(1-\alpha)<1/100\).
Since \(2^{1/100}<c\), the first comparison costs at most
\(c(b_1+b_2)\). The sum of all corrections costs at most
\(c^2 b_0 z/(1-z)\), by summing the geometric series with ratio
\(65537^\alpha\rho^{5\alpha-4}\le z\).
The rational inequalities in Appendix~\ref{app:check} give
\begin{equation}\label{eq:budget}
 \frac{g\theta}{27q}-c(b_1+b_2)-c^2 b_0\frac{z}{1-z}>\gamma .
\end{equation}
Paths ending at the first run are dominated by its full output.
Adding the positive correction bounds by the triangle inequality
therefore gives \(\mathcal E_k^{1/q}\le
(1-\gamma)\mathcal E_{k-1}^{1/q}\). Raise to \(q\) and use
\((1-\gamma)^q\le1-\gamma\).
\end{proof}

\section{The lower bound for a fixed pole}\label{sec:selection}

We now pass from conditional time densities to space-time balls
about the limiting contact. This requires controlling both the
density at a finite stage and the motion still to come. Let
\[
 R_j=j^{16}\lambda_j,\qquad A_0=16+6/\theta,\qquad
 k_s(r)=r^s\log(e/r)^{A_0}
\]
for sufficiently small \(r>0\). Write \(\HH_p^{k_s}\) for Hausdorff
measure using this gauge and \(d_p\). Only the behavior at zero
will matter. Let \(Z_j=(X_{\tau_j},\tau_j)\) with \(X\) the free
spatial process, and similarly \(Z_\infty\).

\begin{lemma}\label{lem:selection}
For either parameter row and any fixed entrance law as in
Proposition~\ref{prop:power}, almost every choice of clocks has the
following property. The conditional law of \(Z_\infty\) before time
seven is the increasing limit of submeasures \(\sigma_N\) satisfying
\begin{equation}\label{eq:gauge}
 \sigma_N(Q(z,r))\le C_N k_s(r)
\end{equation}
at every center and all sufficiently small radii. In particular it
vanishes on all \(\HH_p^{k_s}\)-null sets.
\end{lemma}
\begin{proof}
Denote the conditional law of \(Z_j\) before seven by \(\nu_j\).
Partition space-time into half-open rectangles of width \(R_j\)
and duration \(R_j^2\). A spatial interval of that width meets at
most \(8R_j/(b\lambda_j)\) groups by separation. Write \(m_B=\nu_j(B)\).
Hölder in time and in the labels gives
\begin{equation}\label{eq:boxes}
 \E\sum_B m_B^q\le
 \left(\frac{8R_j}{b\lambda_j}\right)^\theta
 R_j^{2\theta}\mathcal E_j .
\end{equation}
Indeed, for each time bin one can split a group density among the
spatial bins and sum their \(q\)-powers before bounding by that of
the full group.

A ball of radius \(3R_j\) centered in a given rectangle meets at
most \(385\) neighboring rectangles, with the same bound on reverse
multiplicity. If \(M_B\) is their total mass, then
\(\sum_B m_B M_B^\theta\le385\sum_Bm_B^q\)
by subadditivity at power \(\theta\) and Young's inequality.
Using \eqref{eq:boxes}, the joint probability that \(\tau_j<7\)
and
\[
 \nu_j(Q(Z_j,3R_j))> j^{A_0}R_j^s
\]
is bounded by a constant times
\[
 j^{-A_0\theta}(R_j/\lambda_j)^\theta
 R_j^{(2-s)\theta}(1-\gamma)^j\le C j^{-6}.
\]
Here \(\lambda_j^{(s-2)\theta}=(1-\gamma)^{j-1}\) by \eqref{eq:s}.

The targets are nested and closed, and the path is continuous.
Since Lemma~\ref{lem:anchor} gives \(\tau_\infty<\infty\) almost
surely, it follows that
\[
 \tau_j\uparrow\tau_\infty \qquad\text{almost surely}.
\]
Starting at time \(\tau_j\), first test the entire tail
\(j+1,j+2,\ldots\). Resume with
older indices as in Lemma~\ref{lem:chain}. The infinite-list times
are stopping times by the same increasing-limit argument.
Even using \(65536\rho^{m-\ell}\) on every edge, the probability of
visiting \(\ell\le j+1\) is bounded by
\((65537\rho)^{j+1-\ell}\). From \eqref{eq:laplace} the expected
defect of each run conditional on reaching it is bounded by
\(2^8\sqrt{\lambda_\ell/H}\), using \(\min(1,x)\le\sqrt x\).
Consequently
\begin{equation}\label{eq:delay}
 \E\left(1-e^{-(\tau_\infty-\tau_j)/H^2}\right)
 \le\frac{2^8\sqrt{\lambda_{j+1}/H}}{1-65537\sqrt\rho}
 \le512\sqrt{\lambda_{j+1}/H}.
\end{equation}
Take \(H=j^{12}\lambda_j/16\). The probability of delay greater
than \(H^2\) is at most \(4096\sqrt\rho\,j^{-6}\). The probability
that the displacement exceeds \(R_j/8\) at some time in
\([\tau_j,\tau_j+H^2]\) is at most \(2j^{-8}\) by the Brownian
maximal inequality.

All three failure probabilities are summable. By Fubini and
Borel--Cantelli, for almost every environment almost every path with
\(\tau_\infty<7\) satisfies the ball bound and
\(d_p(Z_\infty,Z_j)\le R_j/8\) for all sufficiently large \(j\).
Keep the paths satisfying these conditions from \(N\) onwards,
and let \(\sigma_N\) be their output law, without renormalization.
If \(R_{j+1}<2r\le R_j,\ j\ge N\), choose a retained path ending
in \(Q(z,r)\), when one exists. The stage-\(j\) positions of all
such paths lie in the ball of radius \(3R_j\) about its stage-\(j\)
position. Hence their mass is at most \(j^{A_0}R_j^s\).
Now \(R_j\le 2r/\rho\) and \(j=O(\log(e/r))\). This proves
\eqref{eq:gauge} and the null-set assertion by coverings.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:main}, lower bound]
Use row I and an environment supplied by Lemma~\ref{lem:selection}
from \(x=1\). From that point the probability of reaching zero by
time one exceeds \(1/4\) by reflection. Apply the anchor trial from
zero for the next five units, allowing any earlier hit. This gives
probability greater than \(2^{-14}\) of absorption by time six.
Since \(C\subset(-\infty,0]\), the chance of absorption before
\(1/128\) is at most \(2e^{-32}\). Choose \(N\) large enough that
the part of \(\sigma_N\) with time in \([1/128,6]\) has mass
greater than \(2^{-15}\).

In elapsed coordinates take the component containing \((1,0)\) of
\(\{t<7\}\setminus D_\infty\). A continuous path cannot leave this
component while remaining in the open complement. The retained law
is therefore a submeasure of the actual exit law, and the terminal
slice bounds all exit times by seven. Write \(\nu\) for the retained
restriction of \(\sigma_N\).

For \(n\ge2\) take the product of this domain with \(\R^{n-1}\).
Start the additional independent Brownian coordinates at zero.
The event defining \(\nu\) and its hitting time depend only on the
original coordinate. Hence the lifted submeasure is
\[
 \dd\widetilde\nu(y,y',u)
   =(4\pi u)^{-(n-1)/2}e^{-|y'|^2/(4u)}
      \dd y'\,\dd\nu(y,u).
\]
Its mass equals that of \(\nu\). If \(z=(x,x',t)\), projection of
the parabolic ball in \(n\) space dimensions gives
\[
 Q_n(z,r)\subset
 \{(y,y',u):(y,u)\in Q_1((x,t),r),\ y'\in B_{\R^{n-1}}(x',r)\}.
\]
Since \(u\ge1/128\) on the retained part, the Gaussian density is
at most \((32/\pi)^{(n-1)/2}\). With \(\omega_{n-1}\) the volume of
the Euclidean unit ball, \eqref{eq:gauge} gives
\begin{align*}
 \widetilde\nu(Q_n(z,r))
 &\le (32/\pi)^{(n-1)/2}\omega_{n-1}r^{n-1}
        \nu(Q_1((x,t),r))\\
 &\le C_{N,n}\,r^{s+n-1}\log(e/r)^{A_0}.
\end{align*}
For \(n=1\) the same bound holds for \(\nu\) itself.
Consequently the retained law charges no set of dimension less than \(s+n-1\), since this
gauge is \(O(r^v)\) for every \(v<s+n-1\). Every full carrier of
the exit law carries this submeasure. Thus
\(\udim\mu\ge s+n-1>n+1+1/4170\). Reflect elapsed time to return
to the physical heat clock.
\end{proof}

\section{A bounded domain for all poles}\label{sec:bounded}

In the previous example a deterministic terminal slice could carry
positive exit mass. To obtain a lower bound on \emph{every} positive
part we construct obstacles that intercept the paths before they
reach the sides or the time faces of a box. We use row II throughout
this section. Put \(K(r)=r^{n-1}k_s(r)\) for small \(r\).

To pass from a single entrance law to all interior poles, we choose
an initial distribution whose surviving part has positive density
on every gap of \(C\). At time zero let the spatial density be
\[
 w(y)=Z^{-1}g_1(y)\min(1,\dist(y,C)^2).
\]
Here \(Z>1/12\) by restricting to \([1,2]\). For \(y\notin C\) the
first permanent contact is at an endpoint of its gap. The density
for each endpoint is bounded by \eqref{eq:ray}, which at distance
\(z\) is at most \(4/z^2\) uniformly in time. Thus the initial
time density is at most \(8/Z<96\), and \(\mathcal E_0\le96^\theta<2\).

Apply Lemma~\ref{lem:selection} with this entrance. Reflection of
the windows across \(t=7/2\) preserves their joint law. We can
therefore fix a single realization on \([0,7]\) with the conclusion
of the lemma for the entrance from either end. Write
\(D=D_\infty\cap(\R\times[0,7])\) for this closed set.

\begin{lemma}\label{lem:allpoles}
For any pole outside \(D\) and either time direction, the law of a
finite first hit of \(D\) vanishes on \(\HH_p^{k_s}\)-null sets.
More precisely, in the open block this law is absolutely continuous
with respect to the reference hit law from the corresponding end.
\end{lemma}
\begin{proof}
Orient the block from zero to seven. Let \(\xi_a\) be the spatial
sublaw of the reference particle alive at time \(a\in(0,7)\).
On each gap of \(C\), paths staying in the gap up to \(a\)
contribute the convolution of \(w\) restricted to that gap with its
Dirichlet heat kernel. This density is strictly positive throughout
the gap, by the positivity of the interval or ray kernel. Since
\(C\) is null, Lebesgue measure is absolutely continuous with respect
to \(\xi_a\).

For a reference-null target in the open block the probability of a
future first hit there from time \(a\) vanishes for \(\xi_a\)-almost
every state by the Markov property. At any \(a\) strictly after a
different launch its surviving law has a density, by domination by
the free Gaussian. It thus has the same null-target property.
For every hit in the open block choose a rational \(a\) between
the later of launch and block start and that hit. A countable
union proves the assertion. At a block endpoint a hit after launch
would require a free Gaussian to lie in \(C\) at a specified time.
Reflection treats the other direction.
\end{proof}

Reflect the block \(D\) across time \(15/2\), writing
\(D^*=\{(x,15-t):(x,t)\in D\}\). The periodic extension is
\[
 \mathcal{D}=\bigcup_{(j,m)\in\Z^2}
       \bigl((D\cup D^*)+(j,16m-15/2)\bigr).
\]
This set is symmetric about time zero and has spatial projection in
\(C+\Z\). Each finite first hit of this locally finite union is a
first hit of one of its copies. Thus Lemma~\ref{lem:allpoles} applies
to the union by countability.

Starting anywhere, in either direction, a full seven-unit block
starts within eight units. From the free position then, a nearest
integer is at distance at most \(1/2\). The probability of reaching
it within one unit is at least
\(\operatorname{erfc}(1/4)>1/2\) by reflection. At that integer
use Lemma~\ref{lem:anchor} for the remaining five units, all within
the block. Earlier hits only shorten this test. Consequently the
chance of hitting \(\mathcal{D}\) within fourteen units is at least
\(p_*=2^{-13}\), uniformly in the starting position and time.

For a spatial coordinate \(i\), scale \(\ell>0\) and shift \(a\), set
\begin{equation}\label{eq:copy}
 \mathcal{D}(i,\ell,a)=
 \{(x,t):((x_i-a)/\ell,t/\ell^2)\in\mathcal{D}\}.
\end{equation}
The same probability bound holds with time \(14\ell^2\).
The hit law from every exterior point vanishes on
\(\HH_p^{K}\)-null sets. Indeed for an individual block its law is
absolutely continuous with respect to the reference law times
Lebesgue measure in the other \(n-1\) coordinates. This follows
from Lemma~\ref{lem:allpoles} and independence at each positive
hitting time. By \eqref{eq:gauge} the product of each \(\sigma_N\)
with Lebesgue measure has a ball bound \(2^{n-1}C_N K(r)\).
Exhaust the reference law and take the countable union over copies.
The parabolic similarities in \eqref{eq:copy} preserve gauge-null
sets because \(K(cr)/K(r)\to c^{s+n-1}\) for every \(c>0\).

\subsection*{The bounded domain}
In \(Q=(-1,1)^n\times(-1,1)\) put \(b_j=1-2^{-j}\) and
\(W_j=b_{j+1}-b_j\) for \(j\ge1\). For each of the intervals
\([b_j,b_{j+1}]\) and \([-b_{j+1},-b_j]\), denoted by \(I\),
we remove the sets
\[
 \begin{aligned}
 &\mathcal{D}(i,\ell,a)\cap\{x_i\in I\},&
       \ell&=W_j/4096,\quad a=\inf I+\ell/2,\quad 1\le i\le n,\\
 &\mathcal{D}(1,\ell,0)\cap\{t\in I\},&
       \ell&=W_j/16 .
 \end{aligned}
\]
The spatial seams have half-integer coordinates in the rescaled
system and miss \(C+\Z\). The family is locally finite in \(Q\).
Take \(\Omega_n\) to be the component containing zero of the open
remainder. The central open box of half-width \(1/2\) is untouched,
and time reflection preserves this component. Its exit times are
bounded by two. As before, leaving the component for the first
time is the same as leaving the open remainder.

Consider a free coordinate crossing the midpoint of a spatial strip.
By the strong Markov property and the second-moment maximal
inequality, its probability of leaving the strip within \(14\ell^2\)
is at most
\[
 \frac{8\cdot14 \ell^2}{(W_j/2)^2}=\frac7{262144}<2^{-15}.
\]
Consequently the conditional probability of hitting the obstacle
before crossing to the next midpoint toward that face is at least
\(2^{-13}-2^{-15}>2^{-14}\). The free coordinate reaches successive
midpoints in order on its way to the face. Starting sufficiently
far along the sequence of strips, the chance of avoiding absorption
through \(k\) crossings is at most \((1-2^{-14})^k\). This excludes
exit mass on the spatial faces.

To reach the terminal time face the particle must cross arbitrarily
many complete time strips. Each has duration \(W_j\ge14(W_j/16)^2\),
so the conditional chance of absorption in it is at least \(p_*\).
Iteration excludes exit mass there as well. Time cuts of individual
obstacles carry no mass by the free density at any strictly later
deterministic instant. At any remaining hit the relevant strip is
active on a neighborhood of the hit. Select a rational time strictly
after launch and before the hit such that the path stays in that
strip from the selected time until the hit. Its observed exit on
this event is the first hit of the full set \eqref{eq:copy} from the
selected time. By the Markov property, countability of the choices
and the full-set estimate, we obtain
\[
 \mu_{\Omega_n}^z\ll\HH_p^K
 \quad\text{for every }z\in\Omega_n\text{ and both clocks}.
\]
Thus each positive part has dimension at least \(n-1+s\).
This proves \eqref{eq:every}.

\subsection*{Regularity of the essential boundary}
We finish the proof of Theorem~\ref{th:bounded} by checking
regularity. Work first in one block, in its original scale and
oriented in the direction of motion. Consider a point \((x,t)\in D\)
at an interior time. Call a scale \(m\) good at \(t\) if no window of
levels \(i<m\) starts in \([t,t+h_m]\), where
\(h_m=5\lambda_m^2\). These older levels are closed at \(t\), so
they remain closed in the test interval. At each sufficiently fine
good scale the anchor trial for the tail \(m,m+1,\ldots\) gives
probability at least \(2^{-12}\) of another hit at a strictly
positive lag at most \(h_m\). Infinitely many good scales imply
arbitrarily fast returns with probability one, by continuity of
probability on decreasing events and the Brownian germ zero-one law.

For a fixed \(m_0\) let \(K_m\) be the set of times failing every
test from \(m_0\) to \(m\). At scale \(m\) this set is covered by
intervals \([a-h_m,a]\) for onsets \(a\) of levels \(i<m\).
Keep the distinct onsets whose intervals meet \(K_m\). At the next
step a surviving old onset has already been counted. A new one at
level \(m\) lies in \([a-h_m,a+h_{m+1}]\) for some retained \(a\).
Since \(5(1+\rho^2)<P\), each such interval contributes at most
one new onset. The initial list is finite on the block, so at step
\(m\) there are \(O_{m_0}(2^m)\) intervals. Combining them with the
\(2^m\) spatial prefixes gives \(O_{m_0}(4^m)\) parabolic balls of
radius \(O(\lambda_m)\). The exceptional set thus has dimension at
most \(2/66\) in the tested space-time plane. The block ends and time
cuts contribute at most \(1/66\) there. Covering the \(n-1\) bounded
free coordinates at the same radii adds at most \(n-1\).
All indices, scales, translations and orientations form a countable
family. At the other interior boundary points immediate hits persist
upon restricting to the active strip, by continuity.

At a spatial face of the box the normal Brownian coordinate crosses
immediately. At a time face, either the path immediately leaves the
box or there are arbitrarily many complete time strips in every
subsequent interval. The uniform conditional probability \(p_*\)
then gives immediate returns to the complement also in this case.

For clarity, immediate returns imply concentration of the exit law
at the boundary point. Fix lags \(0<b<\delta\) from that point.
The free spatial laws from nearby interior points at the fixed
absolute time of lag \(b\) converge in total variation to the law
from the boundary point. Apply the Markov property to the event of a
complement hit between the two fixed times. Earlier exits already
satisfy the time bound. Send the starting point to the boundary and
then \(b\) to zero. Finally let \(\delta\downarrow0\) and apply the Brownian maximal
inequality to the spatial displacement. This proves
convergence in probability of the exit point and hence the required
boundary limits for continuous data.

We use the essential boundary convention of \cite[\S3]{BG}.
A path at its first exit approaches from the physical future for the
heat equation, so it cannot exit at a singular point with no such
interior approach. At a semi-singular point this is precisely the
one-sided approach in the Perron condition. For a bounded continuous
ambient test function, an upper Perron function bounded below
dominates the exit expectation. Indeed the supercaloric comparison
on compact interior cylinders gives the stopped inequality there.
Iterate up to an interior exhaustion and apply Fatou at exit.
Equivalently one can take successive cylinders of radius half the
parabolic distance to the complement, capped at one. Their stopping
points tend to the exit, since an accumulation at an interior point
would contradict path continuity and the positive limiting radius.
Lower Perron functions give the reverse inequality.
Resolutivity \cite[Theorem~3.3]{BG} identifies the Brownian law
with caloric measure. Reflection gives the adjoint statement.
The possible exceptional set has dimension at most \(n-1+1/33<n\)
and is heat-polar by \cite{TW}. This completes the proof of
Theorem~\ref{th:bounded}.

\section{Packing dimension of caloric measure}\label{sec:packing}

The upper bound of Theorem~\ref{th:main} fails for parabolic
packing dimension, denoted by \(\dP\).

\begin{theorem}\label{th:packing}
For every \(n\ge1\) there is a domain with an interior pole for which
\(\tau<1\) almost surely and \(\udim\mu=n\), while
\(\dP E=n+2\) for every Borel set \(E\) of positive exit measure.
\end{theorem}

\begin{proof}
The size of each generation of boxes will control Hausdorff
dimension, while their spacing will determine packing dimension.
Use the equivalent spatial sup norm. A box of size \(r\) has
spatial side \(r\) and time length \(r^2\).
Start with \([0,1]^n\times[1,2]\). For \(j\ge1\) let
\[
 a_j=2^{j^2},\qquad m_j=2^{n a_j},\qquad
 \ell_j=2^{1-(n+2)a_j}.
\]
Divide each parent into \(m_j^n\) spatial and \(m_j^2\) temporal
cells. In each cell keep the concentric closed box of size \(\ell_j\)
times the parent size. Let \(E\) be the compact intersection and set
\[
 R_j=\prod_{i\le j}\ell_i,\quad P_j=\prod_{i\le j}m_i^{n+2},
 \quad v_j=R_{j-1}/m_j,\qquad P_0=R_0=1 .
\]
Thus \(m_j \ell_j\le1/8\) and \(P_j R_j^n=2^{nj}\).
If \(A_j=\sum_{i\le j}a_i\), then
\[
 \begin{aligned}
 \log_2(1/R_j)&=(n+2)A_j-j,\\
 \log_2(1/v_j)&=(n+2)A_{j-1}-(j-1)+na_j .
 \end{aligned}
\]
Since \(A_{j-1}=o(a_j)\), we have
\begin{equation}\label{eq:spacing}
 \frac{\log P_j}{\log(1/R_j)}\longrightarrow n,\qquad
 \frac{n\log(1/R_j)}{\log(1/v_j)}\longrightarrow n+2 .
\end{equation}
The first limit gives \(\dH E\le n\).

Give every child equal conditional mass, defining a probability
\(\sigma\) on \(E\). We estimate its potential for the kernel
\(d_p^{-n}\). At \(z\in E\), classify other points by the first
generation \(j\) at which their box differs. With a spatial grid
offset \(p\in\Z^n\) and time offset \(q\in\Z\), the two boxes are
separated by at least \(7v_jD/8\), where
\(D=\max(\norm p_\infty,\sqrt{|q|})\ge1\).
There are \(O_n(u^{n+2})\) offsets with \(D\le u\) for \(u\ge1\).
Summing the shells \(2^h\le D<2^{h+1}\) gives
\[
 \int_{\text{first difference at }j}d_p(z,w)^{-n}\dd\sigma(w)
 \le \frac{C_n}{P_jv_j^n}\sum_{2^h\le m_j,\ h\ge0}2^{2h}
 \le\frac{C_n'}{P_{j-1}R_{j-1}^n}=C_n'2^{-n(j-1)}.
\]
There are no atoms. Each fixed generation has positive separation,
so the integrals over balls of shrinking radius tend to zero uniformly
by the summable tail. Comparing with a nearest point of \(E\) extends
this conclusion to all centers, with doubled radius and factor \(2^n\).

As \(W\le C_nd_p^{-n}\), the potential
\(U(z)=\int W(w-z)\dd\sigma(w)\) is bounded and continuous.
Its minimum on \([-3/2,3/2]^n\times\{0\}\) is positive since the
support is in \([0,1]^n\times[1,2]\). Stop at the first hit of \(E\)
or at time three, when \(U=0\). As in Lemma~\ref{lem:F}, the hit
probability on this starting cube is bounded below by \(p_n>0\).

The probability of visiting a box of size \(r\) at times bounded
away from zero is at most \(Cr^n\). Indeed the free density at
the start of the interval is bounded. Enlarging the spatial cube
by the maximum of the independent Brownian increments over time
\(r^2\) gives expected volume \(O_n(r^n)\) by scaling.

Let \(\nu\) be any submeasure of the first-hit law on \(E\). The
visit estimate bounds \(\nu(Q(z,r))\le Cr^n\) at small radii.
A ball of radius \(v_j\) meets only boundedly many level-\(j\)
boxes by separation of the parents and the regular grid inside
each parent. Therefore
\[
 \nu(Q(z,v_j))\le C_n R_j^n=v_j^{\,n+2-o(1)}
\]
by \eqref{eq:spacing}. Thus a maximal \(v_j\)-separated subset of
any \(F\subset E\) of positive outer \(\nu\)-measure has at least
\(c_F R_j^{-n}\) points, since their \(v_j\)-balls cover \(F\).
The balls of radius \(v_j/3\) about these points are disjoint.
For \(u<n+2\) their diameters to power \(u\) sum to at least
\(c_{F,u}v_j^u R_j^{-n}\to\infty\). Hence \(F\) has infinite
\(u\)-dimensional packing premeasure. Every countable cover of a
positive set contains such a member after intersection with \(E\),
so the packing dimension of the set is \(n+2\). The bound at all
radii gives Hausdorff dimension at least \(n\).

To make the conclusion hold for the entire exit law, repeat the
construction on successive time intervals. Put \(\rho_j=2^{-j},\ t_1=0,\ t_{j+1}=t_j+3\rho_j^2\). Then
\(t_j\uparrow1\). In the \(j\)-th block remove every copy
\[
 (3\rho_j b,t_j)+\{(\rho_j x,\rho_j^2 t):(x,t)\in E\},
 \qquad b\in\Z^n .
\]
Take the component of the origin in the complement of this union
in \(\{t<1\}\). Local finiteness there gives an open set. At time
\(t_j\) any surviving particle is within sup distance \(3\rho_j/2\)
of a lattice origin. Comparison with that copy alone gives conditional
probability at least \(p_n\) of some hit in the block. Thus survival
through \(J\) blocks is at most \((1-p_n)^J\), and the terminal
slice carries no mass.

Each copy is separated in time from the pole, so the visit estimates
hold for the exit law on that copy. A positive set has positive
mass on at least one copy, giving both dimension lower bounds.
The countable union carries the entire law and has Hausdorff
dimension at most \(n\).
\end{proof}

\clearpage
\appendix
\section{Rational bounds for the constants}\label{app:check}

The lower bounds require two finite computations. The first bounds
the integral in \eqref{eq:proxy} by a sum over \(10{,}368\)
intervals. The second substitutes the parameters from
Section~\ref{sec:clocks} into \eqref{eq:budget}. All the numerical
inequalities used in these two steps follow from the rational
operations and remainder bounds below.

\subsection*{The entropy integral}
Set \(r=v^2\). On each interval \([2^m,2^{m+1}]\) for
\(m=-18,\ldots,2\), take the consecutive points
\(2^m(1+i/512)\), \(0\le i\le512\), and stop at \(v=5\).
This gives twenty complete intervals of \(512\) subdivisions each
and a final \(128\) subdivisions of \([4,5]\).
On a panel \([v,w]\), both \(L_*\) and \(U_*\) take values between
\(L_*(w^2)\) and \(U_*(v^2)\) by monotonicity. Convexity therefore
bounds the contribution of the first term by
\[
 (w^2-v^2)\max\{\Psi(L_*(w^2)),\Psi(U_*(v^2))\}.
\]
For an upper enclosure of the maximum evaluate \(\Psi\) at the
two outer endpoints, rounding the first argument down and the
second up. For the second term use
\((w^2-v^2)17B_*(w^2)/(12\pi P^{5/2})\), since \(B_*\) increases.
The weight \(w^2-v^2\) is the exact length in the original variable
\(r\). For the upper bound on \(B_*\) use the lower bound on \(j\)
in its logarithm.

Rational bounds for square roots follow by rounding
\(\sqrt{10^{24}x}\) down to an integer and adding one for the upper
endpoint, then dividing by \(10^{12}\). For arctangents use the
reciprocal identity and subtraction from \(\pi/4\) to reduce to
\([0,1/2]\). The alternating expansion through degree 31 has an
upper remainder \(x^{33}/33\). Machin's identity
\[
 \pi=16\arctan(1/5)-4\arctan(1/239)
\]
gives rational bounds for \(\pi\) by the same alternating expansion.
For \(x=2^k z,\ 1\le z<2\), evaluate \(k\log2+\log z\) with
the appropriate endpoints for the sign of \(k\). With \(u=(z-1)/(z+1)\),
\[
 0\le\log z-2\sum_{i=0}^{11}\frac{u^{2i+1}}{2i+1}
 \le\frac{2u^{25}}{25(1-u^2)} .
\]
The same formula at \(z=2\) encloses \(\log2\).
To evaluate \(\Psi\), use the upper logarithms at each positive
endpoint. For the renewal error, use a lower bound for \(\pi\sqrt P\)
in the denominator. Sum the rational contributions with their exact
weights. Rounding the bounds on the arguments and function values
outward to multiples of \(10^{-12}\) gives the following estimates.
\begin{center}
\renewcommand{\arraystretch}{1.15}
\begin{tabular}{@{}l@{\qquad}r@{}}
\toprule
Contribution per cycle & Upper bound\\
\midrule
First term of \eqref{eq:proxy} on \([b^2,25]\) & \(-0.218313811596\)\\
Renewal error on \([b^2,25]\) & \(0.012080020351\)\\
Ages below \(b^2\) & \(0.000205637349\)\\
Change of spatial label & \(0.000064847134\)\\
\bottomrule
\end{tabular}
\end{center}
Their sum is less than \(-0.205\), as used in \eqref{eq:gain}.

\newpage
\subsection*{The contraction and the dimension}
For either row of the parameter table in Section~\ref{sec:clocks}, set
\[
 \mathcal R=
 \frac{g\theta}{27q}
 -c(b_1+b_2)-c^2b_0\frac{z}{1-z}-\gamma .
\]
Here \(g\) is given in \eqref{eq:pair}, \(b_1,b_2\) in
\eqref{eq:couple} and \(b_0\) in \eqref{eq:chain}. We use
\(c=101/100\), \(z=c\,65537\rho\) and the rational upper bound
\(h=693147181/10^9\) for \(\log 2\). Substitution gives the
following strict lower bounds for the two differences.
\begin{center}
\renewcommand{\arraystretch}{1.18}
\setlength{\tabcolsep}{12pt}
\begin{tabular}{@{}lccc@{}}
\toprule
Row & \(N\) & \(\mathcal R\) exceeds & \(N\gamma-M\theta h\) exceeds\\
\midrule
I & 4170 & \(2\cdot10^{-16}\) & \(3\cdot10^{-8}\)\\
II & 26000 & \(2\cdot10^{-9}\) & \(3\cdot10^{-7}\)\\
\bottomrule
\end{tabular}
\end{center}
The positivity of \(\mathcal R\) proves \eqref{eq:budget}.
The last column gives \(N\gamma>M\theta\log 2\), and
\(-\log(1-\gamma)>\gamma\) now implies \(s>2+1/N\)
by \eqref{eq:s}. In particular, row I yields the strict excess \(1/4170\) in
Theorem~\ref{th:main}, while row II yields \(1/26000\) in
Theorem~\ref{th:bounded}.

The finite bounds above can be obtained entirely by rational
arithmetic with the indicated remainders. The scripts accompanying
\cite{Caloric} provide a supplementary check. The Lean files cover
the normalized contact identity, determinant algebra and selected
scalar inequalities. The proofs for the exit laws are given in
Sections~\ref{sec:contact}--\ref{sec:packing}.

\end{document}